\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\usepackage[T1]{fontenc}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Hidden cycle affinities from one stationary sensor: finite interventions, realizability, and kinetic limits},pdfauthor={Mark Gladden},pdfsubject={C109 / CXS61-06n: hidden cycle affinities from stationary interventions}}
\usepackage{cleveref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}

\newcommand{\ainj}{\boldsymbol a}
\newcommand{\bypass}{\mathfrak b}

\title{Hidden cycle affinities from one stationary sensor:\\finite interventions, realizability, and kinetic limits}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can one stationary occupation identify the affinity of a specified cycle whose transitions are never observed? We consider a finite connected bidirected Markov network with known symmetric controls on the cycle and two sensor spokes, but unknown rates and an arbitrary fixed finite exterior. For a cycle of length $\ell\geq3$, a prescribed table of $(\ell+2)(\ell+3)+1$ readings, changing at most two barriers at once, generically determines the original cycle affinity and the entire controlled response. Only the reference rates must be generic; compatible competitors may have arbitrary positive real rates and different finite exteriors. Low-order determinant coefficients, common-generator constraints, and a positive quadratic form resolve the inverse. Identification is separate from physical existence: a necessary-and-sufficient test realizes a specified oriented response pair, when feasible, using at most $3\ell+4$ ordinary states. A 31-reading boundary table is nonrealizable despite admissible probability data and is approached by physical models. On a uniquely reconstructed driven-cycle chart, ordinary occupation data impose a relative hidden-escape-rate cost proportional to $1/\delta$, where $\delta$ is the remaining sensor-mass slack; an explicit construction attains the leading coefficient. Weighted readout preserves affinity identification, but kinetic inference additionally requires a supplied exterior-weight floor. These are exact stationary results, not full-network reconstruction or noise-uniform inference.
\end{abstract}
\vspace{0.7em}
]
\section{Introduction}
A cycle can carry nonequilibrium driving even when none of its transitions is observed. Can its affinity nevertheless be identified from changes in one stationary occupation? We study an active experiment: the endpoints of a specified cycle and two links to a sensor are known and individually controllable, but their rates and the rest of the finite network are unknown. The economy is in the readout, not in the number of actuators. Symmetric control changes both directions of a selected edge by the same factor, changing kinetic routing without changing any cycle affinity.

Stationary-response theory explains why such an experiment can contain thermodynamic information. Owen, Gingrich, and Horowitz bound responses to symmetric kinetic perturbations by nonequilibrium driving~\citep{Owen2020}. Aslyamov and Esposito express static probability and current responses in terms of the graph's incidence structure~\citep{Aslyamov2024}. Bebon and Speck establish mutual linearity of stationary observables under single-edge control~\citep{BebonSpeck2026}. Bao and Liang go beyond response bounds: their finite-perturbation identities also permit inference of an entire one-control response curve from suitable response information~\citep{BaoLiang2026}. For several controlled edges, Dal Cengio and coauthors derive affine relations between network currents for admissible input sets~\citep{DalCengio2025}. The question here is different: can a \emph{fixed finite table of one occupation}, without directional derivatives or observed currents, determine an original cycle product across every compatible finite exterior?

Passive temporal observations provide complementary information. Transition-based waiting-time distributions determine a unicyclic affinity and constrain multicyclic networks~\citep{Meer2022}; they also constrain microscopic hidden paths and their topology~\citep{Maier2025}. Directed event records can reconstruct boundary excursion kernels under source--target closure~\citep{Gu2026}. We do not observe these records. Instead, we assume calibrated access to several known edges while the exterior remains fixed. Nor is the target a marginal effective affinity inferred by stalling an observed current~\citep{Polettini2017}: it is the rate product around the specified original cycle. These observation contracts should not be ranked by the number of sensors alone.

The algebraic starting point is equally important. Read-once determinant learning and principal-minor assignment~\citep{Aravind2026}, and the characterization of principal-minor equivalence~\citep{Chatterjee2024}, address closely related reconstruction ambiguities. Here the data are values of a \emph{ratio} of two determinants, not a freely queryable determinant oracle. The two matrices must come from the same positive Markov generator. That common origin supplies constraints absent from an arbitrary principal-minor problem.

The article follows three questions. Section~\ref{sec:inverse} proves generic finite identification: singleton and pair interventions determine higher-order response coefficients and the original cycle affinity. Section~\ref{sec:realization} asks whether a \emph{specified oriented pair} has any positive physical realization. Section~\ref{sec:kinetic} then shows why approaching a realizability boundary requires fast hidden motion. One triangle example connects the three questions. Exact identification, physical existence, and stable inference are distinct: in particular, the boundary example is algebraically fixed but nonphysical and has no positive rejection radius against noisy data.

\section{Model, intervention, and target}\label{sec:model}
Let $k_{ij}$ denote the rate from $i$ to $j$ in a finite continuous-time Markov chain. The graph is connected and simple, and every present undirected edge has a strictly positive rate in both directions. We use a column generator, $Q_{ji}=k_{ij}$ for $i\ne j$, and the column Laplacian $L=-Q$. The stationary vector $\pi$ is normalized by $\one^T\pi=1$.

The known controlled subgraph is shown in Figure~\ref{fig:setup}. The labelled retained vertices are $\cK=\{0,1,\ldots,\ell\}$, with sensor $0$ and $\ell\geq3$. The controlled edges are
\begin{equation}
 \begin{gathered}
 a=01,\qquad b=02,\qquad c=12,\\
 P:1\longrightarrow\ell\longrightarrow\cdots\longrightarrow2.
 \end{gathered}
 \label{eq:controls}
\end{equation}
Thus $m=\ell+2$ edges are controlled. The arrows specify a matrix convention, not one-way dynamics. The target is the original directed cycle $1\to2\to\cdots\to\ell\to1$, with
\begin{equation}
 \cA=\log E,\qquad
 E=\frac{k_{12}k_{23}\cdots k_{\ell1}}
          {k_{21}k_{32}\cdots k_{1\ell}}.
 \label{eq:target}
\end{equation}
A control $b_e>0$ multiplies \emph{both} rates of edge $e$ by $b_e$, leaving every other rate fixed. It therefore preserves all cycle affinities. The target \eqref{eq:target} is a dimensionless rate-ratio affinity; identifying it does not identify a cycle current or an entropy production rate. Uncontrolled chords, sensor connections, indirect bypasses, and arbitrarily many exterior states are allowed. A second unobserved \emph{direct parallel channel} on a controlled pair is not allowed. This resolved-channel assumption is essential, especially for the kinetic conclusions.

\begin{figure}[t]
\centering
% Editable protocol schematic. Arrows specify matrix orientations, not irreversible rates.
\begin{tikzpicture}[x=.88cm,y=.74cm,>=Stealth,
 state/.style={circle,draw,minimum size=5.8mm,inner sep=0pt,font=\small},
 lab/.style={font=\small,fill=white,inner sep=1pt}]
\node[state,fill=black!8] (s) at (0,2.25) {$0$};
\node[state] (a) at (-1.55,.6) {$1$};
\node[state] (b) at (1.55,.6) {$2$};
\node[state] (p) at (0,-1.1) {$3$};
\draw[->,thick] (s)--node[lab,above left] {$a$} (a);
\draw[->,thick] (s)--node[lab,above right] {$b$} (b);
\draw[->,thick] (a)--node[lab,above] {$c$} (b);
\draw[->,thick] (a)--node[lab,below left] {$P$} (p);
\draw[->,thick] (p)--(b);
\node[font=\small] at (0,2.93) {read only $\pi_0$};
\node[draw,dashed,rounded corners,align=center,font=\small,inner sep=4pt]
 (ext) at (0,-2.22) {unknown fixed exterior};
\draw[dashed] (p)--(ext);
\draw[dashed] (a) to[out=210,in=180] (ext.west);
\draw[dashed] (s) to[out=10,in=0] (ext.east);
\end{tikzpicture}
\caption{One sensor, several known controls. The triangle case has five controlled edges and one readout at $0$. Solid arrows set the matrix convention; every edge is physically bidirected. Longer cycles subdivide the complementary path $P:1\to3\to2$. The target orientation is $1\to2\to3\to1$, opposite to $P$. Dashed connections illustrate uncontrolled exterior access, not a restriction on where attachments may occur.}
\label{fig:setup}
\end{figure}

The observable is either $f(\mathbf b)=\pi_0(\mathbf b)$ or
\begin{equation}
 f(\mathbf b)=\frac{R\pi_0(\mathbf b)}{\sum_v W_v\pi_v(\mathbf b)},
 \qquad W_v>0,\quad 0<R\leq W_0,
 \label{eq:weighted}
\end{equation}
with weights and gain fixed across interventions. The source-row transformation $k_{ij}\mapsto k_{ij}/W_i$ converts \eqref{eq:weighted} to $(R/W_0)$ times an ordinary stationary occupation. It preserves cycle affinities. Identification therefore tolerates unknown fixed positive weights. Translating the result into constraints on the \emph{original physical rates} requires more care; Section~\ref{sec:kinetic} states the additional assumption explicitly.

The experiment reads the baseline $f_0=f(\one)$ and, for each singleton or unordered pair $F$ of controlled edges, the two values $f_F(2)$ and $f_F(3)$. In $f_F(t)$ all edges in $F$ have multiplier $t$ and all others have multiplier one. A pair is never measured at a mixed $(2,3)$ setting. The total is
\begin{equation}
 N_\ell=1+2m+2\binom m2=m(m+1)+1.
 \label{eq:count}
\end{equation}
For $\ell=3,4,6,20$, this gives $31,43,73,507$ readings. They are exact stationary values: the count does not include a guarantee on sampling duration, statistical accuracy, or calibration error.

\subsection{A running triangle example}\label{sec:runningexample}
Consider retained vertices $0,1,2,3$ and one exterior hub $4$. In the order shown, the forward and reverse rates are
\begin{center}
\small
\begin{tabular}{@{}c c@{\qquad}c c@{}}
\toprule
Edge & Rates & Edge & Rates\\\midrule
$01$ & $(2,3)$ & $04$ & $(31,37)$\\
$02$ & $(5,7)$ & $14$ & $(41,43)$\\
$12$ & $(11,13)$ & $24$ & $(47,53)$\\
$13$ & $(17,19)$ & $34$ & $(59,61)$\\
$23$ & $(23,29)$ & &\\\bottomrule
\end{tabular}
\end{center}

Only the five left-column edges are controlled. Thus the table contains one baseline, ten singleton readings, and twenty pair readings. The hub and the displayed rates generate an exact test case; they are \emph{not} supplied to the inverse. The same example will identify an affinity, reach a nonrealizable boundary when its baseline is changed, and quantify the required hidden speed. The accompanying files call this fixture \texttt{HUB}; it is distinct from the \texttt{PRIME31} formal-verification fixture in Appendix~\ref{app:certificate}.

\section{Finite identification of the original cycle}\label{sec:inverse}
\begin{theorem}[Fixed-table generic identification]\label{thm:generic}
For each $\ell\geq3$ and each fixed admissible finite exterior topology, there is a nonempty algebraic-open dense set of positive reference rates on which the $N_\ell$ readings determine the entire function $f(\mathbf b)$ for all positive settings of the same controls and the original affinity \eqref{eq:target}. The statement holds separately for every fixed positive readout-weight vector. Every compatible positive finite competitor has the same answers, even with different exterior dimension, topology, weights, or gain. Only the reference rates must belong to the generic set.
\end{theorem}

Here algebraic-open means the nonvanishing locus of finitely many polynomial guards within a fixed positive rate space. The theorem is not an all-positive identifiability statement, a minimum-reading theorem, or a polynomial-time guarantee for an arbitrary input table. The proof has three steps: extract the singleton and pair determinant coefficients; resolve their finite orientation ambiguity using common-generator constraints; then cancel propagation factors in a ratio of matched forest minors. The second step is the essential completion argument: low-order principal minors do not in general determine the higher-order minors of arbitrary matrices.

\subsection{The coupled determinant response}
Let $U$ be the $\ell\times m$ reduced incidence matrix of \eqref{eq:controls}, with head-minus-tail columns and the sensor row removed. The controlled rate matrix $D$ has a row $k_{i0}e_i^T$ for a spoke $0i$, and a row $-k_{ij}e_i^T+k_{ji}e_j^T$ for an oriented hidden edge $i\to j$. After the fixed-weight transformation when needed, let $S$ be the full killed Laplacian obtained by removing the sensor. Write $T=(S^{-1})_{\{1,\ldots,\ell\},\{1,\ldots,\ell\}}$.

The matrix determinant lemma, applied also to stationary normalization, gives matrices $B$ and $A$ such that
\begin{align}
 B&=DTU,\nonumber\\
 \frac{f(\mathbf b)}{f_0}
   &=\frac{\det(I+\Delta B)}{\det(I+\Delta A)},
   \qquad\Delta=\diag(b_e-1),\label{eq:response}\\
 A-B&=j h^T,\qquad h^T=q^TU,\qquad q>0.\label{eq:physicalrankone}
\end{align}
Here $A,B\in\R^{m\times m}$, $D\in\R^{m\times\ell}$, and $T\in\R^{\ell\times\ell}$. The vector $j$ contains the oriented stationary currents of the effective ordinary model; $q$ consists of its mean hitting-time coordinates for the sensor. The exterior remains inside the inverses. In particular, neither local response matrix is assumed to be a projection. Appendix~\ref{app:bridge} gives the common-origin derivation and the finite reconstruction equations.

Put $\alpha_F=\det A[F,F]$, $\beta_F=\det B[F,F]$, with empty minors one. For one controlled edge $e$, the response is already a linear-fractional function:
\begin{equation}
 \frac{f_{\{e\}}(1+d)}{f_0}=\frac{1+d\beta_e}{1+d\alpha_e}.
 \label{eq:singleton}
\end{equation}
Two distinct nonflat levels determine its two coefficients. For a pair, the already recovered singleton coefficients leave two new unknowns, which the same two levels determine. To write both cases at once, after the proper-subset coefficients have been found, set $\rho_d=f_F(1+d)/f_0$, $d=1,2$, and
\begin{equation}
 t_d=\frac{\rho_d\sum_{T\subsetneq F}\alpha_Td^{|T|}
                     -\sum_{T\subsetneq F}\beta_Td^{|T|}}
                    {d^{|F|}}.
 \label{eq:td}
\end{equation}
Then $\beta_F-\rho_d\alpha_F=t_d$. Whenever the measured gap $\rho_1-\rho_2$ is nonzero,
\begin{equation}
 \alpha_F=\frac{t_2-t_1}{\rho_1-\rho_2},\qquad
 \beta_F=t_1+\rho_1\alpha_F.
 \label{eq:extract}
\end{equation}
No coprimality assumption about the two determinant polynomials is used. A flat measurement gap lies outside this sufficient chart; it is not evidence of physical impossibility.

\subsection{Orientation is constrained by the same generator}
Define $d_i=\beta_i$, $g_i=\alpha_i-\beta_i$ and, for $i\ne j$,
\begin{align}
 p_{ij}&=d_id_j-\beta_{ij},\
 K_{ij}&=d_ig_j+d_jg_i-(\alpha_{ij}-\beta_{ij}).
 \label{eq:invariants}
\end{align}
On the nonzero-signal chart $g_i\ne0$, introduce
\begin{equation}
 Z_{ij}=\frac{B_{ij}}{j_i h_j},\qquad Z_{ii}=\frac{d_i}{g_i}.
\end{equation}
The observations fix the unordered pair $\{Z_{ij},Z_{ji}\}$ through
\begin{equation}
 Z_{ij}+Z_{ji}=\frac{K_{ij}}{g_ig_j},\qquad
 Z_{ij}Z_{ji}=\frac{p_{ij}}{g_ig_j}.
 \label{eq:quadraticpairs}
\end{equation}
Thus every real physical competitor lies in a finite set of orientations. This is a real-root statement, not a search restricted to rational rates.

For a chosen orientation let $G=\diag(g_i)$ and
\begin{equation}
 \widehat B=GZ,\qquad \widehat A=G(Z+\one\one^T).
 \label{eq:canonical}
\end{equation}
These are simultaneous diagonal conjugates of the physical pair, so they give the same determinant response and principal minors. They are not yet in the physical coordinates needed for the support test in Section~\ref{sec:realization}. The two known incidence cycles are
\begin{equation}
 \nu_0=(-1,1,-1,0,\ldots,0)^T,\quad
 \nu_1=(0,0,-1,1,\ldots,1)^T.
\end{equation}
Every compatible orientation must admit a nonzero vector $h$, with $h_a>0$, satisfying
\begin{equation}
 \nu_s^Th=0,\qquad Z\diag(\nu_s)h=0\quad(s=0,1).
 \label{eq:cycles}
\end{equation}
A full-column-rank stacked system excludes that orientation for \emph{every} finite exterior. The potential coordinates obtained by integrating $h$ must be positive; the edge differences $h_i$ themselves need not be positive.

\subsection{Why the generic conclusion holds at every length}
The three anchor edges and each path edge have only eight local orientation alternatives. Necessary cycle and rate-row relations give a finite set of rejecting residuals. A small exact positive seed, together with transient subdivision, proves that the corresponding guard polynomials are not identically zero at any cycle length.

The remaining path orientations are controlled by a positive quadratic form. At a physical seed, their block has the form $\one v^T+\mathsf D$, with $\mathsf D$ diagonal and strictly positive and the $v_i$ distinct. An orientation swap adds a skew-symmetric matrix $\Omega$ whose nonzero entries are $\Omega_{ij}=v_i-v_j$. The physical cycle equations force a competing potential vector $x$ to satisfy fixed scalar constraints and $(\mathsf D+\Omega)x=c_*\one$. Since $x^T\Omega x=0$, completing a square forces $x=c_*\mathsf D^{-1}\one$. A maximum argument on any nonempty swap component then excludes $\Omega\ne0$. The homogeneous version yields a nonzero full-rank minor for each wrong orientation. Appendix~\ref{app:generic} supplies the seed, the subdivision limits, and the genericity argument for arbitrary fixed exterior topologies. Tests at finitely many lengths are not used as a substitute for that argument.

Once the pair is completed, four positive matched-forest minors give the target directly:
\begin{equation}
 E=\frac{\beta_{\{b,c\}}\,\beta_{\{a\}\cup P}}
          {\beta_{\{a,c\}}\,\beta_{\{b\}\cup P}}.
 \label{eq:foresttarget}
\end{equation}
The pair minors share one principal Green minor; the full-path minors share another. Both propagation factors and the sensor-return rates cancel. This is the original controlled-cycle product, not the affinity of a Schur-reduced cycle. The higher-order minors in \eqref{eq:foresttarget} are \emph{predicted} by completion; they require no higher-support intervention. For the running triangle example, the certificate gives $E=4807/6409$, although none of the cycle transitions is observed.

\subsection{Exact certificates and their limits}\label{sec:certificates}
For the triangle, a compact certificate starts with the literal 31 readings, covers every real competitor by three quadratic factorizations, and uses polynomial remainder identities to exclude seven branches and isolate the eighth. Competitors need not have rational coordinates or simple residual roots. Appendix~\ref{app:certificate} gives the real-evaluation argument, source equations, and rational example; a separate real-algebraic example tests irrational roots.

A failed guard or an unresolved zero branch returns \emph{unresolved}. It is not silently discarded. Successful conditional uniqueness likewise does not prove that a compatible model exists. Positive-energy and later exact screening certificates can reduce computation on particular charts; they do not change the observation count or establish a generic polynomial-time orientation algorithm. The physical existence question has a different answer.

\section{Which response pairs are physical?}\label{sec:realization}
Positive realization theory distinguishes an input--output formula from a positive state-space implementation; Benvenuti and Farina make this distinction explicit for positive linear systems~\citep{BenvenutiFarina2004}. Our realization problem is more specific: the controlled endpoints and symmetric channels must be preserved, but the finite exterior may be chosen freely.

The input to this section is an \emph{oriented physical-coordinate pair} $A,B$ and $0<f_0<1$, with
\begin{equation}
 B=CU,\qquad A-B=j q^TU,\qquad q>0,\quad q_1=1,\quad j\ne0.
 \label{eq:chart}
\end{equation}
After inverse completion, undoing the diagonal conjugation in \eqref{eq:deconjugate} recovers the physical coordinates. Here $q_1=1$ fixes the rank-one factorization scale: $q$ is a normalized hitting-time potential and $j$ is the compensating current factor, not an independently measured current. A flat pair $A=B$ is outside this chart, not declared impossible.

A scalar response need not specify a unique pair. The test below concerns this \emph{given pair and baseline}. To infer nonrealizability of an observation table, one must also exclude all alternative compatible pairs; the hub example uses the exhaustive certificate of Appendix~\ref{app:certificate}.

Positive realization separates existence of positive dynamics from minimal realization dimension~\citep{BenvenutiFarina2004}. The object here is a controlled stationary response pair, rather than a single-input single-output transfer function. Eliminating the exterior gives an exact stationary Schur complement with positive retained mass weights. Directed Kron reduction and Markov-flow aggregation are established methods~\citep{SugiyamaSato2022,MacKayRobinson2018}. We retain the mass terms as well as the effective transitions, because the mass terms decide physical realizability here.

\begin{theorem}[Physical realization of an oriented pair]\label{thm:realization}
Under \eqref{eq:chart}, the specified oriented pair $A,B$ together with baseline $f_0$ has a realization in the model of Section~\ref{sec:model} if and only if there exist a real matrix $H\in\R^{\ell\times\ell}$ and an injection vector $\ainj\in\R^\ell$ with the following properties.

\textup{(i)} $D=CH$ has the exact controlled supports and strict rate signs: spoke rows are positive returns, and hidden-edge rows have negative source and positive target entries.

\textup{(ii)} For $R_H=H-UD$, define
\begin{equation}
 r_{ij}=-(R_H)_{ji}\quad(i\ne j),\qquad
 r_{i0}=\sum_k(R_H)_{ki}.
 \label{eq:residual}
\end{equation}
These rates are nonnegative and $r_{ij}>0$ if and only if $r_{ji}>0$.

\textup{(iii)} $\ainj_{\rm ctl}=C\ainj+j$ vanishes on hidden-edge rows and has strictly positive spoke entries $k_{01},k_{02}$. Set $k_{0i}=0$ for other retained vertices. Then $r_{0i}=\ainj_i-k_{0i}\geq0$ and $r_{0i}>0$ if and only if $r_{i0}>0$.

\textup{(iv)} The effective weights obey
\begin{equation}
 \overline W_H^T=q^TH>0,\qquad
 \overline W_0=1-q^T\ainj\geq f_0.
 \label{eq:effectiveweights}
\end{equation}

\textup{(v)} If $r_{01}>0$ or $r_{02}>0$, then $\overline W_0>f_0$ strictly.

When these conditions hold, an ordinary positive bidirected model with no readout weights or gain reproduces the \emph{whole} controlled response using at most $3\ell+4$ states.
\end{theorem}

\begin{figure}[t]
\centering
% One positive bidirected bridge. Every drawn line represents both rate directions.
\begin{tikzpicture}[x=.90cm,y=.74cm,
 state/.style={circle,draw,minimum size=6mm,inner sep=0pt,font=\small},
 lab/.style={font=\small,fill=white,inner sep=1pt}]
\node[state,fill=black!8] (zero) at (-1.6,0) {$0$};
\node[state] (port) at (1.6,0) {$i$};
\node[state] (v) at (0,1.65) {$v$};
\draw[thick] (zero)--node[lab,below] {controlled spoke} (port);
\draw[dashed,thick] (zero)--node[lab,above left] {$k_{0v},k_{v0}$} (v);
\draw[dashed,thick] (v)--node[lab,above right] {$k_{vi},k_{iv}$} (port);
\node[font=\small,align=center] at (0,2.35) {uncontrolled exterior state};
\end{tikzpicture}
\caption{A bypass carries mass as well as flow. An uncontrolled bridge can coexist with the resolved controlled spoke without adding a parallel direct channel. At stationarity its occupation is $p_v=(k_{0v}p_0+k_{iv}p_i)/(k_{v0}+k_{vi})$, and its contribution to the effective $0\to i$ rate is $k_{0v}k_{vi}/(k_{v0}+k_{vi})$. A finite positive bypass therefore contributes positive sensor-source mass. Fast exits can make that mass small, but not zero. This is the mechanism behind the strict realization inequality and the kinetic boundary.}
\label{fig:bridge}
\end{figure}

The strict condition has a physical meaning. A residual transition parallel to a controlled sensor spoke cannot be a second direct channel. It must use an eliminated component, which contributes positive stationary mass at the sensor source. A permitted gain cannot erase that mass. An uncontrolled direct sensor edge to a vertex without a controlled spoke does not force the same strict inequality.

The test does not search over unknown dimensions. For each retained hidden vertex $k$, restrict $C$ to the controlled rows not incident to $k$. In any physical realization this matrix has rank $\ell-1$ and nullspace $\operatorname{span}(He_k)$. Deleting $k$ from the controlled graph leaves the remaining vertices connected to the sensor, which proves this rank statement by a rooted spanning tree. Normalizing the $k$th coordinate to one recovers the $k$th column of $H$. The hidden current equations are
\begin{equation}
 C_{\rm hidden}\ainj=-j_{\rm hidden}.
 \label{eq:injection}
\end{equation}
Their rank is $\ell$ when the hidden cycle is driven and $\ell-1$ when its affinity is zero. Thus the remaining problem is inconsistent, a point, or a one-dimensional affine feasibility problem with strict and weak endpoints. It takes $O(\ell^4)$ field operations \emph{given the oriented pair}; this is neither a bit-complexity statement nor an orientation-recovery algorithm.

For sufficiency, the inequalities first construct a weighted retained core. A bridge state replaces each residual component parallel to a controlled edge, and leaves supply the remaining positive mass. Appendix~\ref{app:realization} proves the criterion and state bound. The constructed model need not be the original model and need not preserve transient statistics or total entropy production.

\subsection{Probability admissibility is not enough}
The coefficients of $B$ and $A$ have rooted-tree probability interpretations. Because $A-B$ has rank one, the complementary kernel
\begin{equation}
 K_{\rm c}=\frac{A-f_0B}{1-f_0}
\end{equation}
satisfies $\det K_{\rm c}[F,F]=(\alpha_F-f_0\beta_F)/(1-f_0)$. Inclusion--exclusion yields three ordinary nonsymmetric determinantal laws. These probability identities belong to established determinantal-process theory~\citep{Poinas2026,Brunel2018}; they do not characterize a common Markov generator.

An exact five-edge example in Appendix~\ref{app:boundary} has all $3\cdot2^5=96$ probability atoms nonnegative, normalized, and consistent with the shared rank-one and incidence conditions, yet violates a necessary local support-rank condition. This excludes that \emph{pair}. By itself it does not exclude a different pair representing the same scalar response. The next example uses an exhaustive observation-to-pair certificate to establish a stronger, observation-level conclusion.

\section{A realizability boundary and its kinetic cost}\label{sec:kinetic}
Fix a realizable oriented pair on the unique-injection chart of \eqref{eq:injection}, which holds when the recovered hidden cycle is driven. In this section, a compatible realization means one realizing \emph{this pair and the stated baseline}. The bounds become conclusions from an observation table when that table fixes the pair, as in the guarded inverse and the hub certificate. Uniqueness of the injection alone is not uniqueness of the pair. Use the normalization $H_{ii}=1$ and let $c_0=(C\ainj+j)_a>0$. The following quantities are determined by this oriented shape:
\begin{align}
 f_*&=\overline W_0,&
 \bypass_i&=r_{0i}/c_0\quad(i=1,2),\nonumber\\
 \bypass&=\bypass_1+\bypass_2,&
 \delta&=f_*/f_0-1,\label{eq:slack}\\
 S_i&=\sum_{j:\{i,j\}\text{ controlled}}r_{ij},&
 \kappa_i&=\frac{S_i}{\overline W_i c_0}\quad(i>0).\nonumber
\end{align}
The dimensionless bypass ratio is denoted by $\bypass$, to distinguish it from the multipliers $b_e$ and the spoke label $b$. If $\bypass>0$, physical realizability requires $f_0<f_*$.

For any compatible original model, let $\cE$ be \emph{all} states outside $\cK$, and define
\begin{equation}
 c=k_{01},\qquad
 \mu=\max_{v\in\cE}\sum_{j\ne v}k_{vj},\qquad
 K_i=\max_{v\in\cE}k_{vi}.
 \label{eq:speeds}
\end{equation}
An empty exterior has these maxima set to zero. $\mu$ is a maximum total escape rate, whereas $K_i$ is a maximum single rate into port $i$. All bounds are relative to the controlled rate $c$.

\begin{theorem}[Hidden-speed constraints]\label{thm:speed}
Suppose the readout contract supplies
\begin{equation}
 W_v/W_0\geq\omega>0\qquad(v\in\cE).
 \label{eq:floor}
\end{equation}
Every compatible finite positive realization obeys
\begin{align}
 \mu/c&>\omega \bypass/\delta &&(\bypass>0),\label{eq:rootbound}\\
 K_i/c&\geq\omega \bypass_i/\delta &&(\delta>0),\label{eq:portbound}\\
 \mu/c&>\omega f_0\kappa_i &&(\kappa_i>0).\label{eq:hiddenbound}
\end{align}
When $\bypass>0$ and $\delta\leq0$, no realization exists. Negative $\delta$ is impossible even if $\bypass=0$. At $\bypass=\delta=0$, only the hidden-source bounds are used. Ordinary occupation, or a fixed dilution $f=\gamma\pi_0$ with $0<\gamma\leq1$, permits $\omega=1$.
\end{theorem}

\begin{proof}[Mechanism of the bound]
Let $H_{\cE}=L[\cE,\cE]$. For an injection from a retained vertex $i$, put
\begin{equation}
 y^{(i)}=H_{\cE}^{-1}k_{i\cE}\geq0,\qquad
 \tau_i=\one^Ty^{(i)}.
\end{equation}
Stationary elimination gives, on a controlled pair,
\begin{equation}
 r_{ij}^{\rm phys}=\sum_{v\in\cE}k_{vj}y_v^{(i)},\qquad
 \widehat W_i=W_i+\sum_{v\in\cE}W_vy_v^{(i)}.
 \label{eq:throughput}
\end{equation}
These are standard throughput and residence-mass relations, rather than new aggregation identities~\citep{MacKayRobinson2018}. Summing over controlled neighbors yields $S_i^{\rm phys}\leq\mu\tau_i$. If $S_i^{\rm phys}>0$, the inequality is strict: a state receiving positive injection from $i$ has a positive bidirectional return to $i$, and that return is not in the controlled-neighbor sum. For a single port, $r_{0i}^{\rm phys}\leq K_i\tau_0$ may be an equality.

Normalize $W_0=1$ so that $R\leq1$. Gauge cancellation gives $\bypass_i=r_{0i}^{\rm phys}/c$ and $\delta=\widehat W_0/R-1\geq\omega\tau_0$. This proves \eqref{eq:rootbound}--\eqref{eq:portbound}. Similarly $\widehat W_i>\omega\tau_i$ and $f_0\kappa_i=R S_i^{\rm phys}/(\widehat W_i c)$ give \eqref{eq:hiddenbound}. Appendix~\ref{app:kinetic} records the normalization identities.
\end{proof}

The floor \eqref{eq:floor} is supplied, not learned. Without it, multiply every exterior source rate and that state's weight by the same $\varepsilon>0$. The full weighted stationary response is unchanged at every positive control, while every exterior escape rate is multiplied by $\varepsilon$. Thus unrestricted weights preclude any positive physical kinetic lower bound of this form. Independently, multiplying \emph{all} rates by a common constant preserves all readings, so no absolute clock is identified.

\begin{theorem}[Sharp leading cost]\label{thm:sharp}
Fix a valid normalized shape on the unique-injection chart with $\bypass>0$. For each $0<f_0<f_*$ there is an ordinary positive simple bidirected realization on at most $3\ell+3$ states satisfying
\begin{equation}
 \frac \bypass\delta<\frac\mu c\leq\frac \bypass\delta+C,
 \label{eq:sharp}
\end{equation}
where $C$ is explicit and independent of $f_0$. If $\mathcal L(f_0)$ is the infimum of $\mu/c$ over all finite ordinary realizations of the fixed pair and baseline, then
\begin{equation}
 \lim_{f_0\uparrow f_*}\frac{\delta\,\mathcal L(f_0)}\bypass=1.
 \label{eq:sharpasymptotic}
\end{equation}
A weighted construction attains the corresponding leading coefficient $\omega$ under \eqref{eq:floor}.
\end{theorem}

The construction allocates all sensor mass slack proportionally to the sensor bypass rates. Its bridge states have escape rates $S/\delta+O(1)$, with $S=r_{01}+r_{02}$. Hidden-only bridges and mass leaves cost only $O(1)$. Appendix~\ref{app:kinetic} gives their rates and $C$. The theorem does not assert an attained infimum, a finite-$f_0$ optimizer, or minimum state count.

\subsection{The hub example: a boundary and a speed cost}\label{sec:example}
For the hub network of Section~\ref{sec:runningexample}, the 31-reading certificate and the realization test give
\begin{align}
 E&=\frac{4807}{6409},& f_0&=\frac{9290451}{40028581},\nonumber\\
 f_*&=\frac{2090351475}{7765544714},& \bypass&=\frac{744}{97},\quad
 \delta=\frac{31}{194}.\label{eq:hubvalues}
\end{align}
For ordinary occupation every compatible model must satisfy
\begin{equation}
 \frac\mu{k_{01}}>48,\qquad
 \frac{K_1}{k_{01}}\geq\frac{43}{2},\qquad
 \frac{K_2}{k_{01}}\geq\frac{53}{2}.
\end{equation}
The hub model has $\mu/k_{01}=97$ and attains both port bounds. Their equality need not occur at the same exterior state in another realization.

Now keep the inferred $A,B$ fixed and replace $f_0$ by $f_*$. All 31 readings remain strictly between zero and one and all 96 determinantal probability atoms remain admissible. The observation certificate still fixes the same pair. Its positive sensor bypasses violate the strict condition in Theorem~\ref{thm:realization}; hence \emph{no} compatible positive finite model exists. For $f_n=(1-10^{-n})f_*$, the construction gives ordinary 12-state models converging to that table. The realizable finite-data set is therefore not closed, and this exact infeasibility has no positive noisy-data rejection radius without additional assumptions.

\begin{figure*}[t]
\centering
\begin{minipage}[t]{.48\textwidth}
\centering\includegraphics[width=\linewidth]{figures/kinetic_cost.pdf}
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}
\centering\includegraphics[width=\linewidth]{figures/sharp_family_excess.pdf}
\end{minipage}
\caption{Approaching the hub boundary with ordinary 12-state models. Left: the constructed relative escape rate and the strict lower bound $\bypass/\delta$. Right: their relative excess, which makes the approach to the leading coefficient visible even where the left curves nearly overlap. The six points use the unchanged exact data for $f_n=(1-10^{-n})f_*$, $n=1,2,3,4,6,9$. Lines only guide the eye. The bound is not attained; these plots do not identify a finite-slack optimizer.}
\label{fig:kineticcost}\label{fig:sharpexcess}
\end{figure*}

A supplied relative speed budget $\mu/c\leq\Lambda$ restores a necessary margin on a \emph{fixed shape}:
\begin{equation}
 f_0<\frac{f_*\Lambda}{\Lambda+\omega \bypass}.
 \label{eq:speedcap}
\end{equation}
This is not a certificate for perturbing the full observation table, which would also perturb the shape and its invariants.

\section{Discussion and limitations}\label{sec:discussion}
Two low-order intervention levels can determine a response whose higher-order coefficients encode a hidden-cycle affinity. Common generator origin and known cycles constrain the determinant orientations beyond rational interpolation alone. Positive energy extends this mechanism to every length, but not with uniform signal strength; the explicit seed contains small rates.

Physical realization is a separate, finite problem once the oriented pair is known. The support constraints and positive mass budget are stronger than probability admissibility. Near the sensor-mass boundary, arbitrarily fast hidden excursions hide their occupation while maintaining a fixed bypass response. The sharp leading speed law quantifies this mechanism without bounding the exterior dimension. Bao and Liang's response theory for first-passage times provides a complementary connection between stationary response and kinetics~\citep{BaoLiangFPT2026}; here the observable remains stationary occupation, and the output is a conditional relative-speed constraint rather than a reconstructed first-passage distribution.

Several limitations are material. Rates and controls must be time independent, the system must reach stationarity, and paired directional scaling must be calibrated exactly. The main inverse is generic, not universal, and the kinetic theorem uses the unique-injection chart. Flat responses, unresolved real branches, unknown direct parallel channels, infinite or non-Markovian exteriors, and unrestricted readout weights are not covered by the corresponding claims. No uniform statistical or calibration guarantee, optimal reading count, full generator, absolute time scale, or total entropy production is inferred. The divisions by measured gaps in \eqref{eq:extract}, the quadratic root separations, and the orientation-rank tests identify concrete conditioning issues. A statistical inverse would need quantitative control of these quantities; exact generic identifiability alone does not provide it.

\section{Verification scope}\label{sec:verification}
The proofs in Appendices~\ref{app:bridge}--\ref{app:kinetic} are the mathematical basis of the article. Lean~4 and mathlib coverage is narrower~\citep{Lean4,Mathlib}. The supplied accepted records establish two distinct results.

The historical record covers a generic 43-reading inverse on a controlled $K_4$, including original normalized local rates and a triangle affinity against all compatible positive connected competitors. This is a six-control triangle result, not the length-four instance of Theorem~\ref{thm:generic}.

The later record proves that every physical two-port model compatible with the literal \texttt{PRIME31} readings has the specified source-oriented pair $A_{23},B_{23}$. Complete real branch coverage, wrong-branch exclusion, and recovery use the same model; rational competitors, simple roots, or a preselected branch are not assumptions. This conditional conclusion does not assert that a compatible model exists.

The all-length generic theorem, pair realization, nonclosed boundary, and kinetic bounds and sharpness have analytic proofs but are not covered by those accepted Lean endpoints. The separate $23$-to-$32$ adapter and literal returned-table replay also remain outside the accepted compiled scope. An uncompiled convenience corollary is not a missing mathematical implication; a missing existence premise cannot be supplied by conditional uniqueness. Appendix~\ref{app:formal} and the verification map record the exact endpoints and exclusions.

These statements report source-matched saved compiler receipts, not a new Lean build. Exact-arithmetic replay checks the finite certificates, and direct generator solves check examples and constructions. Neither replaces the general proofs or external mathematical peer review.

\section{Research method and contributions}
Mark Gladden directed this work through the AbPh program at EQP AI, including its AI-assisted research, criticism, formalization, and manuscript preparation. OpenAI models contributed substantively to hypotheses, derivations, proof drafts, counterexamples, code, literature comparison, criticism, formalization, and writing. Repeated extension, critic, and blinded AI-review passes were internal controls, not human peer review. The author is responsible for the submitted claims, verification scope, and release.

The replay log separates finite exact-arithmetic checks, general analytic proofs, and formal compilation. The records do not establish total human effort, model compute, or research cost; no such totals are asserted.

\section*{Acknowledgments and availability}
The author thanks the cited researchers and the Lean and mathlib communities. The response formulations, observation-contract distinctions, and determinant-learning perspectives credited above informed the presentation. Citation implies neither participation nor endorsement.

Editable source, exact certificates, selected unchanged evidence, verification receipts, and a source/version index accompany this manuscript. A persistent archive identifier remains to be assigned at public deposition. The records document the accepted formal scope; they are not a portable replacement for the complete Lean environment.

\clearpage
\onecolumn
\appendix
\renewcommand{\theequation}{\Alph{section}\arabic{equation}}
\renewcommand{\theHequation}{\Alph{section}.\arabic{equation}}
\section{Physical response matrices and the direct-cycle formula}\label{app:bridge}
\setcounter{equation}{0}
All statements in this appendix apply to the effective ordinary generator obtained from \eqref{eq:weighted}. The constant dilution cancels in $f/f_0$. Let $U_{\rm full}$ contain the full incidence columns $e_j-e_i$, and let $V^T$ contain the corresponding rows $-k_{ij}e_i^T+k_{ji}e_j^T$. Then
\begin{equation}
 L(\mathbf b)=L+U_{\rm full}\Delta V^T.
\end{equation}
Let $M$ be $L$ with row $0$ replaced by $\one^T$, and let $\overline U$ be $U_{\rm full}$ with row $0$ replaced by zero. Removing the sensor coordinate gives $S$, $U_H$, and $V_H$. If the full model has $n$ states, $U_{\rm full}$ and $\overline U$ are $n\times m$, $U_H$ is $(n-1)\times m$, and $U$ in the main text is the $\ell\times m$ restriction to the retained hidden vertices. All other rows of $U_H$ vanish. Positivity and connectedness make $S$ a nonsingular killed $M$-matrix and $M$ invertible. The matrix-tree theorem, or the determinant lemma together with stationary normalization, gives
\begin{equation}
 B=V_H^TS^{-1}U_H,
 \qquad A=V^TM^{-1}\overline U,
 \qquad \frac{f(\mathbf b)}{f_0}
 =\frac{\det(I+\Delta B)}{\det(I+\Delta A)}.
 \label{eq:fullAB}
\end{equation}
This use of tree polynomials is standard in stationary response theory; the single-edge decomposition in Ref.~\citep{BebonSpeck2026} is a useful closely related formulation.

To see that the difference has a common physical origin, solve $My=\overline Ux$. The hidden equations give
$y_H=S^{-1}U_Hx+(\pi_H/\pi_0)y_0$, and $\one^Ty=0$ gives
$y_0=-\pi_0\one^TS^{-1}U_Hx$. Therefore
\begin{equation}
 M^{-1}\overline Ux
 =\begin{pmatrix}0\\S^{-1}U_Hx\end{pmatrix}
       -\pi\,\one^TS^{-1}U_Hx.
\end{equation}
Since $V^T\pi=-j$,
\begin{equation}
 A-B=jh^T,\qquad h^T=\one^TS^{-1}U_H=q^TU,
\end{equation}
where $q$ is the restriction of the positive hitting-time row $\one^TS^{-1}$. This is stronger than fitting an arbitrary rank-one difference to the observations. Both matrices also annihilate every known incidence cycle on the right.

The coefficient of $\prod_{e\in F}(b_e-1)$ in a determinant in \eqref{eq:fullAB} is its principal minor indexed by $F$. For the selected singleton and pair forests, $\alpha_F$ and $\beta_F$ are positive rooted-tree inclusion probabilities and lie in $(0,1]$. Equations~\eqref{eq:td}--\eqref{eq:extract} consequently recover the same coefficients for every compatible competitor. Expanding a two-by-two principal minor of $A=B+jh^T$ gives
\begin{equation}
 K_{ij}=B_{ij}j_jh_i+B_{ji}j_ih_j.
\end{equation}
Together with $p_{ij}=B_{ij}B_{ji}$ and $g_i=j_ih_i$, this proves \eqref{eq:quadraticpairs}. If $D_h=\diag(h_i)$, then
\begin{equation}
 \widehat B=D_hBD_h^{-1},\qquad
 \widehat A=D_hAD_h^{-1}.
 \label{eq:deconjugate}
\end{equation}
No entrywise positivity of $h$, $B$, or $Z$ is asserted.

For completeness, write $T=(S^{-1})_{J,J}$, $J=\{1,\ldots,\ell\}$ and $\Delta_{12}=\det T[\{1,2\},\{1,2\}]>0$. Expanding the controlled rate rows against the incidence columns gives
\begin{align}
 \beta_{\{b,c\}}&=k_{20}k_{12}\Delta_{12},&
 \beta_{\{a,c\}}&=k_{10}k_{21}\Delta_{12},\label{eq:pairforests}\\
 \beta_{\{a\}\cup P}&=k_{10}(k_{23}k_{34}\cdots k_{\ell1})\det T,&
 \beta_{\{b\}\cup P}&=k_{20}(k_{1\ell}k_{\ell,\ell-1}\cdots k_{32})\det T.
 \label{eq:pathforests}
\end{align}
The path sets have $\ell$ rows and columns, so their determinants factor through the full selected $T$. The indicated positive rate products are obtained by successively eliminating the leaves of each oriented forest. Positivity of the Green minors follows from complementary principal minors of the nonsingular killed $M$-matrix. Taking the ratio proves \eqref{eq:foresttarget}; no effective-cycle affinity is substituted for the original product.

\section{All-length orientation rigidity and genericity}\label{app:generic}
\setcounter{equation}{0}
\subsection{Finite anchor and mixed-edge tests}
Normalize $h_a=1$ and write $h_b=r$, $h_c=r-1$. For the three anchor rows, \eqref{eq:cycles} becomes
\begin{equation}
 (Z_{ib}-Z_{ic})r+Z_{ic}-Z_{ia}=0,
 \qquad i=a,b,c.\label{eq:anchor}
\end{equation}
Each of the three unordered anchor pairs has two orientations, giving eight assignments. A nonzero linear coefficient fixes $r$; every row must agree, with $r>0$ and $r\ne1$ on this chart. A branch with undetermined $r$ remains unresolved unless another necessary equation excludes it.

Put $u_*=\beta_{\{b,c\}}/\beta_{\{a,b\}}=k_{12}/k_{10}$ and $v_*=\beta_{\{a,c\}}/\beta_{\{a,b\}}=k_{21}/k_{20}$. The controlled rows satisfy
\begin{equation}
 B_{c,*}=-u_*B_{a,*}+v_*B_{b,*}.
\end{equation}
For a path edge $e$, this gives
\begin{equation}
 \frac{g_cZ_{ce}}{r-1}+u_*g_aZ_{ae}
                  -\frac{v_*g_bZ_{be}}r=0.\label{eq:mixedrow}
\end{equation}
Its row-$e$ instance of \eqref{eq:anchor} and \eqref{eq:mixedrow} test all eight orientations between $e$ and the anchors. These conditions are necessary for a positive physical competitor regardless of its exterior.

A concrete small witness uses $\ell=3$, with the following forward/reverse rates in the displayed edge order:
\begin{equation}
 \begin{array}{c|ccccc}
 \text{edge}&01&02&12&13&23\\\hline
 (k_{ij},k_{ji})&(13/48,19/64)&(53/192,4)&(3/64,1)&(1/64,1)&(1,2).
 \end{array}\label{eq:smallseed}
\end{equation}
In the displayed $23$ column, $k_{23}=1$ and $k_{32}=2$; the path convention is $13,32$. The baseline is $192/401$, the target is $E=3/2$, and the normalized edge-potential vector is
$(1,1/3,-2/3,-1/3,-1/3)$. All fifteen two-level gaps are nonzero. The seven wrong anchor assignments have a nonzero cycle residual, and each path edge has exactly one of eight mixed assignments surviving. Table~\ref{tab:seedguards} records rejecting residuals. The complete readings, root pairs, and exact row checks are supplied as unchanged machine-readable witnesses, so the finite calculation can be reproduced without knowing the seed rates in the inverse.

\begin{table}[htbp]
\centering
\caption{Finite guard witness for \eqref{eq:smallseed}. Each column uses the preserved lexicographic orientation order of its own three unordered root pairs. The anchor column lists the first nonzero cycle residual after solving its pivot row; the two mixed columns list the row-$e$ cycle residual. Anchor address 0 and mixed address 1 are retained; their remaining necessary equations also vanish. All other displayed entries are nonzero. The full ordering, both mixed residuals, and literal readings are in the accompanying \texttt{energy\_seed\_3} files.}
\label{tab:seedguards}
\begin{tabular}{@{}c c c c@{}}
\toprule
Address & Anchor residual & First path edge & Second path edge\\\midrule
0 & $\text{retained}$ & $\frac{66967}{6264}$ & $\frac{17243}{6264}$ \\
1 & $\frac{12431}{3915}$ & $0$ & $0$ \\
2 & $\frac{93722923}{1134045}$ & $\frac{89423}{31320}$ & $\frac{23659}{31320}$ \\
3 & $\frac{92305789}{1134045}$ & $\frac{-6817}{870}$ & $\frac{-5213}{2610}$ \\
4 & $\frac{1397485}{151119}$ & $\frac{368519}{7830}$ & $\frac{84611}{3915}$ \\
5 & $\frac{12431}{2895}$ & $\frac{379747}{10440}$ & $\frac{196891}{10440}$ \\
6 & $\frac{485611}{265}$ & $\frac{153583}{3915}$ & $\frac{153583}{7830}$ \\
7 & $\frac{460749}{265}$ & $\frac{297943}{10440}$ & $\frac{176039}{10440}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Subdivision makes each finite guard nontrivial at every length}
Replace a marked path edge $u$--$v$, with rates $a,b$ and multiplier $t$, by $u$--$w$--$v$ with
\begin{equation}
 k_{uw}=\varepsilon^{-1},\quad k_{wu}=\varepsilon^{-2},\quad
 k_{wv}=ta/\varepsilon,\quad k_{vw}=tb.
 \label{eq:subdivide}
\end{equation}
Hold the new edge $u$--$w$ at baseline in the selected observations and carry the old control on $w$--$v$. Exact stationary elimination gives
\begin{equation}
 \pi_w=\frac{\varepsilon\pi_u+\varepsilon^2tb\pi_v}{1+\varepsilon at},
 \qquad k_{uv}^{\rm eff}=\frac{ta}{1+\varepsilon at},\quad
 k_{vu}^{\rm eff}=\frac{tb}{1+\varepsilon at}.
 \label{eq:subdivideeffective}
\end{equation}
The added mass tends to zero, and every fixed selected reading tends to the original one. Normalized determinant coefficients converge too: the eliminated diagonal supplies a common factor proportional to $1+\varepsilon at$, whose baseline-normalized value tends to one.

It is important to control oriented entries rather than infer them from unordered limits. If $e$ denotes the retained subdivided control, block elimination gives
\begin{align}
 B^{\rm new}_{ij}&=B^{\rm eff}_{ij} &&(j\ne e),\nonumber\\
 B^{\rm new}_{ie}&=\frac{B^{\rm eff}_{ie}}{1+\varepsilon at} &&(i\ne e),\label{eq:subdividetransfer}\\
 B^{\rm new}_{ee}&=\frac{B^{\rm eff}_{ee}+\varepsilon at}{1+\varepsilon at}.\nonumber
\end{align}
The backward equation is
$q_w=(q_u+\varepsilon atq_v+\varepsilon^2)/(1+\varepsilon at)$.
Thus the marked currents, potential differences, and normalized $Z$ entries converge. Reversing the local construction lets a marked edge remain on either half. Repeated subdivisions therefore preserve any prescribed one or two marked path edges at arbitrary positions in a longer path.

Each individual gap, root-separation, anchor, or mixed-edge rejecting guard at a longer length has an assignment approaching a nonzero small-seed value. Its rational numerator is consequently not the zero polynomial. Taking a finite product proves that all these guards hold on a dense algebraic-open set. This is an individual-polynomial argument followed by finite intersection, not an assertion that one numerical family has every guard nonzero at every length.

\subsection{The positive-energy lemma}
After the anchor and mixed orientations have been fixed, suppose a physical candidate has path block
\begin{equation}
 Z_{ij}=v_j\ (i\ne j),\qquad Z_{ii}=v_i+\mathsf D_i,\quad \mathsf D_i>0,
 \qquad Z_{ai}=\kappa v_i,\quad Z_{ic}=\gamma,
 \label{eq:energypattern}
\end{equation}
with distinct $v_i$ and $\kappa\ne0$. Define, locally in this argument,
\begin{equation}
 s=r-1,\quad L_* = Z_{ac}s/\kappa,\quad
 c_* =\gamma s-L_*,\quad w_i=\mathsf D_i^{-1},
\end{equation}
and assume
\begin{equation}
 c_*\ne0,\qquad c_*\sum_iw_i=s,\qquad
 c_*\sum_i v_iw_i=L_*.
 \label{eq:energynorm}
\end{equation}
The candidate's full cycle equations and integrated positive vertex potentials are also checked.

\begin{lemma}[Positive-energy orientation rigidity]\label{lem:energy}
Under these conditions no different path orientation satisfies the physical cycle equations with $h_a=1$. Every wrong path orientation has a full-column-rank homogeneous cycle stack, whereas the true stack has a one-dimensional kernel.
\end{lemma}
\begin{proof}
A swap of the pair $i,j$ changes the path block by a skew-symmetric entry $\Omega_{ij}=v_i-v_j$, $\Omega_{ji}=v_j-v_i$. A competing block is therefore $\one v^T+\mathsf D+\Omega$. Its path-potential vector $x$ must obey
\begin{equation}
 \one^Tx=s,\qquad v^Tx=L_*,\qquad (\mathsf D+\Omega)x=c_*\one.
\end{equation}
Multiplying by $x^T$ and using $x^T\Omega x=0$ gives $\sum_i\mathsf D_ix_i^2=c_*s$. Hence
\begin{equation}
 \sum_i\mathsf D_i(x_i-c_*w_i)^2
 =c_*s-2c_*s+c_*^2\sum_iw_i=0.
\end{equation}
Thus $x=c_*w$ and $\Omega w=0$. Choose a vertex with largest $v_i$ in any nontrivial connected component of the swap graph. Its row is a sum of terms $(v_i-v_j)w_j$, all nonnegative and at least one positive. This contradicts $\Omega w=0$.

For the homogeneous statement, the fixed anchor block makes its three components proportional to the reference by a scalar $\lambda$. The same equations have $s,L_*,c_*$ multiplied by $\lambda$ and force $x=\lambda c_*w$. Any nonempty swap then forces $\lambda=0$, and all components vanish. For the true orientation the same computation leaves exactly the reference span. The homogeneous statement, rather than mere inconsistency after normalization, supplies the nonzero minors used below.
\end{proof}

\subsection{Physical seeds for the energy argument}
The pattern \eqref{eq:energypattern} must come from a generator. On the \emph{isolated} controlled graph, $S=UD$ and
\begin{equation}
 B=D(UD)^{-1}U,\qquad I-B=C_{\rm cyc}(L_{\rm cyc}C_{\rm cyc})^{-1}L_{\rm cyc},
 \label{eq:seedprojection}
\end{equation}
where $C_{\rm cyc}$ contains the two incidence-cycle columns and the rows of $L_{\rm cyc}$ span the left kernel of $D$. The projection identity is used only for this seed, never for a local pair in an arbitrary exterior.

Degree-two internal path vertices make each path column of $L_{\rm cyc}$ a positive multiple $\tau_i$ of one vector. With forward path rates $\varphi_i$, reverse rates $b_i$, sensor returns $s_1,s_2$, and chord rates $c_{12},c_{21}$, one may take
\begin{equation}
 \begin{split}
 L_0&=(c_{12}/s_1,-c_{21}/s_2,1,0,\ldots,0),\\
 L_1&=(\varphi_0/s_1,-b_{\rm last}\tau_{\rm last}/s_2,0,\tau_0,\ldots,\tau_{\rm last}),
 \qquad \tau_0=1,\quad \frac{\tau_i}{\tau_{i-1}}=\frac{b_{i-1}}{\varphi_i}.
 \end{split}
\end{equation}
Here $\varphi_0$ denotes the first forward path rate. The cycle product is
\begin{equation}
 L_{\rm cyc}C_{\rm cyc}=
 \begin{pmatrix}-A_*&-1\\-B_*&\sum_i\tau_i\end{pmatrix},
 \quad A_*=1+c_{12}/s_1+c_{21}/s_2>0,
 \quad B_*=\varphi_0/s_1+b_{\rm last}\tau_{\rm last}/s_2>0.
\end{equation}
Equation~\eqref{eq:seedprojection} then gives the column pattern in \eqref{eq:energypattern}, with $\mathsf D_i=1/g_i$. The actual cycle equations supply \eqref{eq:energynorm} when the path $g_i$ are positive.

For an explicit positive family, set
\begin{equation}
 d=2^{-\ell-2},\quad \varepsilon=2^{-2\ell},\quad
 J_P=-\frac d{2^{\ell-1}-1},\quad J_c=-d/2,\quad
 k_{12}=3d/2,\quad k_{21}=1.
\end{equation}
Along $P$, use first forward rate $\varepsilon$, all later forward rates $2$, and all reverse rates $1$. Let
\begin{equation}
 s_1=\frac{1-(3d/2)(\ell-1)-\varepsilon}{\ell},\qquad
 s_2=\ell+1.
\end{equation}
Set unnormalized masses $p_0=p_1=1$, and recursively $p_{\rm next}=f_ip_i-J_P$ along $P$; this gives $p_2=2d$. Choose
\begin{equation}
 k_{01}=s_1+J_c+J_P,\qquad k_{02}=2ds_2-J_c-J_P.
\end{equation}
All rates and masses are positive. For example $s_1\geq27/(32\ell)$ and
$\ell(|J_c|+|J_P|)\leq5/64$ give $k_{01}\geq49/(64\ell)>0$.
The hitting-time coordinates satisfy $q_1=\ell$, $q_2=1$ and decrease by one along every edge of $P$. The internal backward equation is $2-1=1$; the endpoint equations are exactly the definitions of $s_1,s_2$. Thus each path $h_i=-1$ and $g_i>0$, while $\tau_i=2^{-i}$ makes the $v_i$ distinct. The cycle product is
\begin{equation}
 E=\frac{3d/2}{\varepsilon 2^{\ell-2}}=\frac32.
\end{equation}
These strict energy conditions hold on a nonempty ordinary open subset of the isolated positive rate space. The exact column pattern is structural for an isolated two-port cycle. This seed has exponentially small rates as $\ell$ increases; it is not a uniform conditioning guarantee.

\subsection{Genericity and arbitrary exterior topology}
Intersect the open energy region with the dense algebraic-open finite-guard locus from subdivision. At a point in the intersection, each wrong anchor or mixed orientation has a nonzero necessary residual, and each wrong path orientation has a nonzero full-column minor by Lemma~\ref{lem:energy}. The true stack has a nonzero rank-$(m-1)$ minor and its physical kernel prevents larger rank.

Every pair orientation is the true pair of rational entries or its transpose. Selecting one rejecting residual or minor for each wrong assignment, and multiplying their cleared numerators with the division and separation guards, gives a nonzero polynomial in the reference rates. The product is finite at each $\ell$; proving its existence does not require enumerating it efficiently. On its nonvanishing locus, no positive real competitor can have another orientation. The true potential and determinant response are unique, and \eqref{eq:foresttarget} fixes the affinity.

For any prescribed connected exterior topology, retain the isolated seed and orient a forest of exterior transitions toward the core. Give each transition to its parent rate one, and set reverse and extraneous rates to zero at this boundary point. The exterior states are transient; the killed block is invertible and has triangular form
\begin{equation}
 \begin{pmatrix}S_{\rm core}&E_*\\0&T_{\rm ext}\end{pmatrix}.
\end{equation}
Core-forced solves have zero exterior components, so the selected matrices and readings equal the seed values. All chosen nonzero guards persist under sufficiently small positive perturbations of the zero rates. Their product is therefore nonzero in the ambient rate space and its positive nonvanishing locus is dense. Each competing finite exterior separately obeys the same local equations, so changing its dimension does not evade the exclusions. Fixed weights are handled by the invertible source-row transformation. This proves Theorem~\ref{thm:generic}; no genericity over an undefined union of dimensions is asserted.

\section{Realization: finite test and positive construction}\label{app:realization}
\setcounter{equation}{0}
\subsection{Necessity and normalization}
Schur elimination of the exterior retains all controlled endpoints. Because the controlled rates do not enter the eliminated block, the same reduction is valid for every positive control setting. The residual effective transitions are nonnegative; a positive path through an eliminated component has a positive reverse path, so their support is bidirected. Eliminated stationary mass is a nonnegative linear combination of retained masses.

Write $H$ for the reduced hidden killed Laplacian, $\ainj$ for the sensor injection, and $\overline W$ for the reduced weights. Then
\begin{equation}
 C=DH^{-1},\quad q^T=\overline W_H^TH^{-1},\quad
 Z_*=\overline W_0+q^T\ainj,\quad
 j=\frac{\ainj_{\rm ctl}-C\ainj}{Z_*},\quad f_0=R/Z_*.
 \label{eq:weightedcore}
\end{equation}
There is no loss in setting $Z_*=1$, $q_1=1$, and $R=f_0$. First divide weights and gain by $Z_*$. If the resulting $q_1=\lambda$, multiply the sensor source rates, its weight, and the gain by $\lambda$, and divide all weights and gain by $\lambda$. The response and $A,B$ stay unchanged and the resulting $q_1$ is one. A positive hidden-source scaling rescales a column of $H,D$ and its mass weight, leaving $C,A,B,q$ unchanged. Thus $H_{ii}=1$ can also be imposed.

Equations~\eqref{eq:weightedcore} give conditions (i)--(iv) of Theorem~\ref{thm:realization}. A positive residual sensor bypass on a controlled pair must traverse an eliminated component in a simple-channel model. Its strictly positive eliminated mass raises the reduced sensor weight above the original sensor weight, which is at least the allowed gain. Hence condition (v) is necessary. Direct uncontrolled sensor edges not parallel to a controlled spoke do not imply this extra mass.

\subsection{Why the finite linear-algebra test is complete}
Restrict $D$ to controlled edges not incident to a hidden vertex $k$. Its $k$th column is zero. Delete $k$ from the controlled graph and choose a spanning tree rooted at $0$ in the remaining graph. The corresponding rate rows have full rank $\ell-1$ on the other hidden coordinates: a vector annihilated by them vanishes first at vertices connected to the sensor, and then successively along the tree. Thus the restricted $D$ has kernel $\operatorname{span}(e_k)$, and the restricted $C=DH^{-1}$ has kernel $\operatorname{span}(He_k)$. The nonzero $k$th coordinate permits the normalization $H_{kk}=1$. This recovers every column, not merely a generic candidate.

The hidden cycle rate rows propagate any null vector by its positive forward/reverse ratios. Closing the cycle permits a nonzero null vector exactly when $E=1$. Their rank is therefore $\ell$ for $E\ne1$ and $\ell-1$ for $E=1$, and the same is true after multiplication by $H^{-1}$. Equation~\eqref{eq:injection} consequently leaves at most one scalar parameter. Once $H$ passes the rate-sign and support tests, all remaining constraints on $\ainj$ are affine. Bidirectional support is handled according to whether the already fixed reverse residual is zero or positive. Open and closed interval endpoints must be retained exactly: an open singleton is empty.

These arguments prove the stated $O(\ell^4)$ field-operation bound by solving $\ell$ nullspace problems and one affine feasibility problem. They do not bound coefficient bit growth, establish numerical conditioning, or solve the preceding orientation problem.

\subsection{Sufficiency and the state bound}
Given a feasible $H,\ainj$, read the controlled rates from $D=CH$ and $C\ainj+j$, and add the residual transitions. The controlled graph is connected, so the weighted core is irreducible. Its killed matrix is $H$, and $\overline W_H^TH^{-1}=q^T$, $\overline W_0+q^T\ainj=1$ give the required pair and baseline.

To replace weights and parallel residual components by ordinary states, scale retained source rates by
\begin{equation}
 \lambda_0=1,\qquad \lambda_i=\frac{2f_0}{\overline W_i}\quad(i>0),
\end{equation}
and aim for mass multipliers $M_0=\overline W_0/f_0\geq1$, $M_i=2$. Place residual transitions on uncontrolled retained pairs directly. For a residual pair parallel to a controlled edge $i$--$j$, add one bridge $v$. Choose positive mass shares $d_i,d_j$ within the unused slack at its endpoints. For the desired source-scaled effective rates $c_{ij},c_{ji}$, set
\begin{equation}
 k_{vi}=\frac{c_{ji}}{d_j},\qquad
 k_{vj}=\frac{c_{ij}}{d_i},\qquad
 k_{iv}=d_i(k_{vi}+k_{vj}),\qquad
 k_{jv}=d_j(k_{vi}+k_{vj}).
 \label{eq:gadget}
\end{equation}
Elimination gives the required residual rates and the stationary mass $p_v=d_ip_i+d_jp_j$. Every hidden endpoint has one unit of slack. A sensor endpoint needing a bridge has strictly positive slack by condition (v). Use sufficiently small shares for all bridges; one additional leaf per retained vertex, with return rate one and outgoing rate equal to its remaining mass requirement, completes the mass. Omit zero-mass leaves.

There are $\ell+1$ retained vertices, at most $\ell+2$ bridges, and at most $\ell+1$ leaves: at most $3\ell+4$ states. Every present edge is positive and bidirected; controlled channels remain individually resolved. The elimination is exact for every control setting because no controlled rate is in a bridge or leaf equation. This proves sufficiency and the state bound, without any claim of transient equivalence or minimality.

\section{All-real certificates for the triangle}\label{app:certificate}
\setcounter{equation}{0}
This appendix specifies the conventional observation-to-certificate implication used by the exact examples. Its arithmetic witnesses and checker are supplied, rather than replacing the implication by a successful rational search. The formal status of individual joins is given only in Section~\ref{sec:verification} and the verification map.

\subsection{A complete finite cover from literal readings}
Use edge indices $0,1,2,3,4$ in the orientation $01,02,12,13,23$. This differs from the main path convention only in the last edge. With $s_1=k_{10}$, $s_2=k_{20}$,
\begin{equation}
 U=\begin{pmatrix}1&0&-1&-1&0\\0&1&1&0&-1\\0&0&0&1&1\end{pmatrix},\qquad
 D=\begin{pmatrix}s_1&0&0\\0&s_2&0\\-k_{12}&k_{21}&0\\-k_{13}&0&k_{31}\\0&-k_{23}&k_{32}\end{pmatrix},
 \qquad B=DTU.\label{eq:triangleUD}
\end{equation}
Every row of $A,B$ has $X_{i2}=X_{i1}-X_{i0}$ and $X_{i4}=X_{i3}-X_{i2}$. Normalize
\begin{equation}
 h=(1,r,r-1,v,v-r+1),\qquad r>0,\quad1+v>0.
\end{equation}
Assume the fifteen measured two-level gaps are nonzero, all $g_i,p_{ij}$ used below are nonzero, and the extracted forest minors lie in $(0,1]$. These are explicit sufficient guards, not extra measurements. Define the positive rate ratios
\begin{equation}
 a_* =\frac{\beta_{12}}{\beta_{01}}=\frac{k_{12}}{s_1},\qquad
 b_* =\frac{\beta_{02}}{\beta_{01}}=\frac{k_{21}}{s_2},\qquad
 B_{2,*}=-a_*B_{0,*}+b_*B_{1,*}.
\end{equation}
Subscripts on $\beta$ in this appendix are \emph{edge indices}. For an arbitrary compatible real physical model, set
\begin{equation}
 x=B_{01},\qquad u=B_{03},\qquad q=B_{13}/B_{03},\qquad z=B_{14}/B_{04}.
\end{equation}
The measured products make all these divisions nonzero. Incidence and the local row relation imply
\begin{align}
 Q_x(X)&=a_*X^2-(a_*d_0+b_*d_1-d_2)X+b_*p_{01},\nonumber\\
 Q_q(X)&=b_*p_{03}X^2+(p_{23}-a_*p_{03}-b_*p_{13})X+a_*p_{13},\label{eq:initialquadratics}\\
 Q_z(X)&=b_*p_{04}X^2+(p_{24}-a_*p_{04}-b_*p_{14})X+a_*p_{14}.\nonumber
\end{align}
The certificate proves a full identity $Q(X)=\operatorname{lc}(Q)(X-r_0)(X-r_1)$ for each polynomial, with nonzero leading coefficient and represented real roots. A point-evaluation root list would not suffice. The three identities cover every real competitor by eight Boolean addresses, including multiplicity. Coefficient fields may be ordered real-algebraic extensions with certified isolating intervals; competitors are not assumed to lie in that coefficient field.

For a covered $(x,q,z)$, write
$y=p_{01}/x$, $c_0=d_0-x$, $c_1=y-d_1$,
$R_*=p_{03}-p_{13}/q$, $Z_*=p_{14}/z-p_{04}$.
The necessary numerator matrix $C(u)$ has rows
\begin{align}
 C_0&=(d_0,x,x-d_0,u,u+c_0),\nonumber\\
 C_1&=(y,d_1,d_1-y,qu,z(u+c_0)),\nonumber\\
 C_2&=-a_*C_0+b_*C_1,\label{eq:Cparam}\\
 C_3&=(p_{03}/u,p_{13}/(qu),-R_*/u,d_3,d_3+R_*/u),\nonumber\\
 C_4&=(p_{04}/(u+c_0),p_{14}/(z(u+c_0)),Z_*/(u+c_0),d_4+Z_*/(u+c_0),d_4).\nonumber
\end{align}
It satisfies the necessary equations
\begin{align}
 F_{\rm lin}(u)&=(q-z)u+c_1-zc_0=0,\nonumber\\
 P(u)&=\beta_{34}u(u+c_0)+d_3Z_*u+d_4R_*(u+c_0)+R_*Z_*=0.
 \label{eq:modulus}
\end{align}
Since $\beta_{34}>0$, $P$ has degree exactly two, possibly with repeated roots. Set $D_0=u(u+c_0)\ne0$, $N=D_0C$. All diagonal, pair-product, and incidence relations become named necessary polynomials after multiplication by this protected denominator. No converse physicality statement is inferred from the cleared equations.

\subsection{The real-evaluation certificate rule}
Let $F$ be a named necessary polynomial and verify, coefficient by coefficient,
\begin{equation}
 F=P Q+r_0+r_1X.
 \label{eq:remainder}
\end{equation}
At \emph{any real} common root $u$ of $P$ and $F$, the row $(r_0,r_1)$ annihilates $(1,u)^T$. Two such rows with nonzero determinant exclude every common real root. One row with $r_1\ne0$ forces $u=-r_0/r_1$; a zero row isolates nothing. This elementary implication does not require a square-free modulus, a radical ideal, or a complete numerical root list. A certificate must account for every address and may not accept with an unresolved branch.

Joint denominator equations follow from the same physical rank-one relation:
\begin{equation}
 C_{ij}g_jh_i^2+C_{ji}g_ih_j^2-K_{ij}h_ih_j=0.
 \label{eq:jointpair}
\end{equation}
The $01$ and $02$ equations are quadratics in $r$ with descending coefficients
\begin{equation}
 P_1=(C_{10}g_0,-K_{01},C_{01}g_1),\quad
 P_2=(C_{20}g_0,-2C_{20}g_0-K_{02},C_{20}g_0+K_{02}+C_{02}g_2).
\end{equation}
Cancelling their quadratic terms gives $\ell_r r+m_r=0$ without division, where
$\ell_r=P_{1,0}P_{2,1}-P_{2,0}P_{1,1}$ and
$m_r=P_{1,0}P_{2,2}-P_{2,0}P_{1,2}$. Recovering $r$ requires $\ell_r\ne0$ unless another argument has already excluded the branch. The case $\ell_r=m_r=0$ is not an inconsistency.

After recovering $r$, multiply \eqref{eq:jointpair} by $D_0$ and write
$J_{ij}(u,v)=A_{ij}^J(u)v^2+B_{ij}^J(u)v+C_{ij}^J(u)$.
Use $J_{03},J_{04}$ to define
\begin{equation}
 \lambda=A_{03}^JB_{04}^J-A_{04}^JB_{03}^J,\qquad
 \eta=A_{03}^JC_{04}^J-A_{04}^JC_{03}^J.
\end{equation}
Then $\lambda v+\eta=0$ necessarily, and
\begin{equation}
 F_{ij}=A_{ij}^J\eta^2-B_{ij}^J\eta\lambda+C_{ij}^J\lambda^2=0
 \label{eq:Fjoint}
\end{equation}
without dividing by $\lambda$. Indeed,
\begin{equation}
 F_{ij}=\lambda^2J_{ij}
 -(\lambda v+\eta)\{A_{ij}^J(\lambda v-\eta)+B_{ij}^J\lambda\}.
\end{equation}
Thus its remainder is necessary even when $\lambda=\eta=0$. Only final recovery $v=-\eta(u)/\lambda(u)$ requires a nonzero divisor. A zero recovery divisor is unresolved unless separately treated, not discarded as nonphysical.

At an isolated point, the checker rechecks the original equations, nonzero denominators, positive vertex potentials, and all measured coefficients. It reconstructs
$A_{ij}=C_{ij}+g_i h_j/h_i$ and replays all readings with positive denominators. For $I=(0,1,3)$, physical support gives
\begin{equation}
 \det B[I,I]=s_1s_2k_{31}\det T>0.
\end{equation}
Writing $w=B[4,I]B[I,I]^{-1}$ yields
\begin{equation}
 w=\left(\frac{k_{32}k_{13}}{s_1k_{31}},-\frac{k_{23}}{s_2},\frac{k_{32}}{k_{31}}\right),\qquad
 E=\frac{a_*(-w_1)}{b_*w_0}
  =\frac{\beta_{12}\beta_{034}}{\beta_{02}\beta_{134}}.
\end{equation}
These local support and sign checks are necessary. Conditional uniqueness follows by taking an arbitrary compatible model through the cover, exclusions, isolation, and recovery; forward replay alone is not the proof.

\subsection{The literal PRIME31 certificate}
The supplied \texttt{PRIME31} table has baseline $5669/16971$. It is \emph{not} the hub table of \eqref{eq:hubvalues}. Its three factor identities are
\begin{align}
 Q_x(X)&=\frac{11}{3}\left(X-\frac{3183}{11338}\right)\left(X-\frac{39819}{124718}\right),\nonumber\\
 Q_q(X)&=\frac{5714943}{128550244}(X+1)\left(X-\frac{7469}{65689}\right),\label{eq:primefactors}\\
 Q_z(X)&=\frac{3744273}{128550244}(X+1)\left(X-\frac{7469}{65689}\right).\nonumber
\end{align}
Address $000$ survives. On each other address, the two source polynomials are the numerator relation $F_{\rm lin}$ and $XF_{\rm lin}$, not joint rows that would presume a safe $r$-recovery divisor. Their verified remainder determinants are
\begin{center}
\begin{tabular}{@{}c r@{\qquad}c r@{}}
\toprule
Address & Nonzero determinant & Address & Nonzero determinant\\\midrule
001 & $1764978429063654/718788296829967507$ & 100 & $8633383056/657180984889$\\
010 & $4111764151918374/718788296829967507$ & 101 & $14129818005709350/718788296829967507$\\
011 & $1359517246343424/138675012938865481$ & 110 & $19875446068051350/718788296829967507$\\
 & &111 & $125753796/4315044721$\\\bottomrule
\end{tabular}
\end{center}
The exact division quotients and rows are in the preserved 8,187-byte certificate. On the surviving address, $r=1580/1701$, and the source-selected $F_{03}$ remainder is a nonzero multiple of $(609/11338,1)$. It forces
\begin{equation}
 u=-609/11338,\qquad
 P(X)=\frac{2381}{5669}(X+609/11338)^2,
 \qquad v=5/189.
\end{equation}
The displayed $P$ is a \emph{polynomial identity}, with its argument understood as an indeterminate; its repeated root is retained. The selected joint row, rather than a replacement radical argument, supplies the isolation used in the certificate chain. The protected denominator is
$D_0=-242991/128550244\ne0$, not positive. The edge-potential vector is
\begin{equation}
 h_{23}=(1,1580/1701,-121/1701,5/189,166/1701),
\end{equation}
and the positive selected $B$ minor is $\det B[I,I]=399/11338$, with $\det T=1/11338$ because $s_1s_2k_{31}=3\cdot7\cdot19=399$. The recovered affinity exponential is $4807/6409$. Positivity is required of the integrated vertex potentials and the appropriate rate/Green quantities, not of all edge differences or measured off-diagonal products.

The hub data have a separate 11,139-byte certificate with their own factors and remainder rows; it returns exactly the pair used in Sections~\ref{sec:example} and~\ref{app:boundary}. An additional exact regression replaces one local rate by $11+\sqrt2$, with $\sqrt2$ specified by $X^2-2$ and isolator $(1,2)$. Its factor cover contains four irrational initial roots and gives $E=(4807+437\sqrt2)/6409$. This checks the real-algebraic implementation, not a new observation theorem.

Finally, changing the representation of the last edge from $23$ to $32$ requires
\begin{equation}
 S_{\pm}=\diag(1,1,1,1,-1),\qquad
 A_{32}=S_{\pm}A_{23}S_{\pm},\quad
 B_{32}=S_{\pm}B_{23}S_{\pm},\quad h_{32}=h_{23}S_{\pm}.
 \label{eq:orientation}
\end{equation}
Both the incidence column and rate row reverse. A one-sided sign change is incorrect. The original target remains $1\to2\to3\to1$; no reciprocal is introduced by this convention change.

\section{Probability-admissible pencils and the nonclosed boundary}\label{app:boundary}
\setcounter{equation}{0}
For any kernel $K$ whose inclusion probabilities are $\det K[F,F]$, exact atoms are obtained by inclusion--exclusion. The determinant generating identity and nonsymmetric setting are standard~\citep{Poinas2026,Brunel2018}. If $A-B$ has rank one, multilinearity makes every principal determinant affine along this direction. Thus $B$, $A$, and $(A-f_0B)/(1-f_0)$ define the three tree-based probability laws used here when their atom inequalities hold. These necessary laws are not promoted to a physical realization theorem.

For the hub rates in Section~\ref{sec:example}, compute the physical $C,A,B,f_0$ in the $32$ convention. Add $1/10$ to the entry of $C$ in the row for edge $12$ and hidden coordinate $3$, obtaining $C'$. Let $B'=C'U$, $A'=B'+(A-B)$. All 96 atoms remain nonnegative and each law sums to one. Shared incidence and positive-factor rank-one structure remain. Yet the three rows of $C'$ for $01,02,12$ have determinant
\begin{equation}
 \frac{120113}{92904510}\ne0.
\end{equation}
Their physical rate rows can involve only hidden coordinates $1,2$, so their rank after any invertible propagation matrix is at most two. This excludes a common generator for the modified pair in every finite exterior dimension. It does not, without another inverse argument, exclude every possible pair with the same scalar response.

For the observation-level boundary, use the \emph{unmodified} hub pair. The driven cycle makes injection unique. The finite realization reconstruction gives
\begin{equation}
 \overline W_0=f_*=\frac{2090351475}{7765544714},\qquad r_{01},r_{02}>0.
\end{equation}
Multiply every normalized response value by $f_*$ rather than the original baseline. Direct exact evaluation gives all 31 readings in $(0,1)$ and all 96 atoms admissible. The separate all-real hub certificate in Appendix~\ref{app:certificate} fixes the same oriented pair from the readings. The reconstructed $H$ is unique up to positive source scalings, and $a$ is unique. Therefore no alternative mass allocation can remove the strict sensor-bypass obstruction $\overline W_0>f_0$. At $f_0=f_*$ it fails, proving finite-observation nonrealizability.

For $f_n=(1-10^{-n})f_*$ the strict inequality holds and Theorem~\ref{thm:realization} constructs ordinary finite realizations. The optimized allocation in the next appendix uses 12 states at $\ell=3$. Their complete controlled response functions, and therefore all 31 readings, converge to the nonrealizable table. Consequently every positive-radius neighborhood of that table contains physical data. Neither boundary interiority nor probability admissibility provides a robust infeasibility margin. The limiting sequence has unbounded rates; a common rate cap is not asserted.

\section{Kinetic invariants and the sharp construction}\label{app:kinetic}
\setcounter{equation}{0}
\subsection{Cancellation of the unknown source clocks}
Use the original physical rates and eliminate $\cE$. Write $H^{\rm phys}$ for the effective killed matrix, $\ainj^{\rm phys}$ for the root injection, and $\widehat W$ for the effective weights. Put
\begin{equation}
 T=(H^{\rm phys})^{-1},\quad q_{\rm raw}^T=\widehat W_H^TT,
 \quad Z_* =\widehat W_0+q_{\rm raw}^T\ainj^{\rm phys},
 \quad \eta=q_{{\rm raw},1}/Z_*>0.
\end{equation}
In the normalized reconstruction,
\begin{equation}
 \ainj=\eta \ainj^{\rm phys},\qquad c_0=\eta c,\qquad
 H=H^{\rm phys}\diag(t_i),\qquad t_i>0.
\end{equation}
The residuals and weights transform as
\begin{equation}
 r_{0i}=\eta r_{0i}^{\rm phys},\quad
 r_{ij}=t_i r_{ij}^{\rm phys},\quad
 \overline W_0=\widehat W_0/Z_*,\quad
 \overline W_i=\frac{\widehat W_i t_i}{\eta Z_*}.
\end{equation}
Since $f_0=R/Z_*$, all unobserved column scales cancel:
\begin{equation}
 \bypass_i=\frac{r_{0i}^{\rm phys}}c,\qquad
 \delta=\frac{\widehat W_0}{R}-1,\qquad
 f_0\kappa_i=\frac{R S_i^{\rm phys}}{\widehat W_i c}.
 \label{eq:gaugecancel}
\end{equation}
These are the identities used in Theorem~\ref{thm:speed}. The cycle must lie on the unique-injection chart; choosing one member of an unresolved injection family would not establish common invariants for every competitor.

The strict throughput inequality follows at finite dimension without a time-scale limit. If $S_i^{\rm phys}>0$, some exterior vertex receives positive direct injection from $i$. Its $y_v^{(i)}$ is positive, and bidirectionality gives $k_{vi}>0$. Thus
\begin{equation}
 \mu\tau_i-S_i^{\rm phys}
 =\sum_v y_v^{(i)}\left(\mu-\sum_{j\in P_i}k_{vj}\right)>0,
\end{equation}
where $P_i$ is the set of controlled neighbors of $i$ and does not contain $i$. This proves the strict combined bounds. For a single port, the inequality $k_{vi}\leq K_i$ need not be strict, explaining the attainable weak port bounds.

\subsection{Allocate the vanishing sensor mass}
Fix a feasible shape with $\bypass>0$, and let $S=r_{01}+r_{02}>0$. Apply retained source scalings
$\lambda_0=1$, $\lambda_i=2f_0/\overline W_i$, so the desired extra masses are $\delta$ at the sensor and one at each hidden retained state. Use one bridge \eqref{eq:gadget} for each residual pair parallel to a controlled edge. Let $d_i^{\rm deg}$ be the number of such bridges incident to hidden vertex $i$.

For a sensor bridge $0$--$i$, allocate sensor mass
\begin{equation}
 d_{(0,i)}=\delta r_{0i}/S.
\end{equation}
For every hidden endpoint of any bridge, allocate mass $1/(2d_i^{\rm deg})$. Hidden endpoints spend at most half their available extra mass. Fill the rest with one leaf of return rate one at each hidden retained vertex; there is no sensor leaf. Residual edges not parallel to controlled edges are implemented directly.

The total exit of a sensor bridge is
\begin{equation}
 S/\delta+4f_0d_i^{\rm deg}r_{i0}/\overline W_i,
\end{equation}
and that of a hidden-only bridge $i$--$j$ is
\begin{equation}
 4f_0\left(d_i^{\rm deg}r_{ij}/\overline W_i+
                 d_j^{\rm deg}r_{ji}/\overline W_j\right).
\end{equation}
Leaves exit at rate one. A permissible explicit constant is
\begin{equation}
 C=\frac1{c_0}\max\left\{1,
 \ \frac{4f_*d_i^{\rm deg}r_{i0}}{\overline W_i}\text{ for sensor bridges},
 \ 4f_*\left(\frac{d_i^{\rm deg}r_{ij}}{\overline W_i}
             +\frac{d_j^{\rm deg}r_{ji}}{\overline W_j}\right)
                  \text{ for hidden-only bridges}\right\}.
 \label{eq:explicitC}
\end{equation}
There are at most $(\ell+1)+(\ell+2)+\ell=3\ell+3$ states. Every present rate is positive, and exact elimination preserves the entire controlled response. Theorem~\ref{thm:speed} bounds every compatible ordinary model below by $\bypass/\delta$; this construction bounds the infimum above by $\bypass/\delta+C$. Multiplying by $\delta/\bypass$ and taking $f_0\uparrow f_*$ proves \eqref{eq:sharpasymptotic} without claiming an attained minimum.

For a supplied weight floor $\omega$, multiply each constructed exterior source row and its readout weight by $\omega$. The weighted response is unchanged and all exterior escape rates scale by $\omega$, proving sharpness of that leading coefficient. This construction is also the direct reason that arbitrary, unboundedly small exterior weights invalidate the ordinary kinetic lower bound.

\section{Formal endpoints and evidence provenance}\label{app:formal}
The accepted records concern different models and different conclusions. Table~\ref{tab:formalscope} separates their mathematical content from the analytic results of this article. Internal AI reviews are evidence-management and criticism records, not external human peer review.

\begin{table}[h]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{.21\textwidth}Xp{.25\textwidth}@{}}
\toprule
Result & Accepted content & Not implied by that endpoint\\\midrule
Historical controlled-$K_4$ inverse & Generic 43-reading inverse, original normalized local rates and triangle affinity; ordinary and fixed-positive-weight statements are separate. & Arbitrary cycle length; the five-control 31-reading theorem.\\[3pt]
Literal \texttt{PRIME31} inverse & For an actual compatible physical two-port model, the source-oriented $A_{23},B_{23}$ pair is fixed, with all-real coverage and same-model recovery. & Existence, weighted-readout adapter, the separate $32$ interface, or the returned-table replay.\\[3pt]
Theorems~\ref{thm:generic}--\ref{thm:sharp} and the boundary example & Analytic arguments in Appendices~\ref{app:bridge}--\ref{app:kinetic}, with separate finite exact checks. & No claim that the general theorems have been compiled in Lean.\\\bottomrule
\end{tabularx}
\caption{Proof and formalization are different kinds of coverage. An analytic proof does not become incomplete merely because it is outside a compiled endpoint.}
\label{tab:formalscope}
\end{table}

The later accepted declaration is
\begin{quote}\small\ttfamily
C109DRE21.Prime31Closure.compatible\_PRIME31\_unique23
\end{quote}
Its hypotheses are an actual \texttt{PhysicalTwoPort} model $m$ and compatibility with the literal \texttt{PRIME31} table; its conclusion is $m.A=A_{23}\land m.B=B_{23}$. The accepted source is \texttt{C109Prime31PhysicalPair.lean}. No selected branch, rational coordinate, fitted pair equality, or existence witness is added to the signature. The recovered potential has signed edge entries; only the integrated vertex potentials and required physical quantities must be positive.

The supplied zero-reuse cold acceptance records 59 modules: 51 unchanged dependencies and eight new DRE21 modules, with 307 standard-only axiom-audit prints. The historical 120-module closure is a separate record, not 120 additional new modules in this continuation. The separate named pairwise-uniqueness corollary, literal display/table-replay declarations, and $23$-to-$32$ adapter are not accepted compiled declarations in that 59-module record. Pairwise equality nevertheless follows mathematically from the displayed conditional equality. General zero-chart recovery, physical existence and realization, and kinetic consequences are not obtained by relabelling this endpoint.

The accompanying verification map supplies declaration names, source hashes, compiler receipts, and the distinction between cold and focused builds. These are preserved acceptance records. The editorial revision includes fresh exact-arithmetic replays and an independent hub calculation, but no fresh Lean compilation and no expansion of accepted formal scope.

\clearpage
\onecolumn
\section*{Formal verification update (24 December 2026)}
This dated update records later Lean verification for manuscript v0.4. The theorem numbering and mathematical claims are unchanged. The verification section and appendices describe the evidence available at manuscript preparation. References to a pending archive identifier describe that preparation stage. This is a revision of \href{https://hexagonmath.org/2612.03861v1}{Hexagon Math 2612.03861}.

\paragraph{Public proof records.}
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000080&version=1}{Palomar Theorem 1 v1} covers the full fixed-table generic identification theorem for arbitrary cycle length and admissible finite exterior. The separate \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000034&version=1}{Palomar finite-scope v1} covers ordinary and weighted $K_4$ identification and the literal conditional \texttt{PRIME31} uniqueness statement. \href{https://github.com/LeanPool/lean-pool/pull/1189}{Merged Lean Pool PR \#1189} contains these four selected declarations.

\paragraph{Additional local Lean verification.}
The original Theorems 2--4 passed local Lean checks. Theorem~\ref{thm:realization} covers necessary and sufficient fixed-chart physical realization. Theorem~\ref{thm:speed} covers the physical weighted-clock constraints. Theorem~\ref{thm:sharp} gives the sharp ordinary infimum limit and a weighted family attaining the stated leading cost. These three results are documented by local checks. The separate \texttt{HUB} example remains outside this selection.


\clearpage
\begin{thebibliography}{99}
\bibitem{Owen2020} J. A. Owen, T. R. Gingrich, and J. M. Horowitz. Universal Thermodynamic Bounds on Nonequilibrium Response with Biochemical Applications. \emph{Physical Review X} \textbf{10}, 011066 (2020). \href{https://doi.org/10.1103/PhysRevX.10.011066}{[source]}.
\bibitem{Aslyamov2024} T. Aslyamov and M. Esposito. General Theory of Static Response for Markov Jump Processes. \emph{Physical Review Letters} \textbf{133}, 107103 (2024); arXiv:2402.13990v2. \href{https://doi.org/10.1103/PhysRevLett.133.107103}{[source]}.
\bibitem{BebonSpeck2026} R. Bebon and T. Speck. Mutual Linearity Is a Generic Property of Steady-State Markov Networks. \emph{Physical Review Letters} \textbf{136}, 137401 (2026). \href{https://doi.org/10.1103/jcm3-57d8}{[source]}.
\bibitem{BaoLiang2026} R. Bao and S. Liang. Nonlinear Response Identities and Bounds for Nonequilibrium Steady States. arXiv:2412.19602v6 (2026). \href{https://arxiv.org/abs/2412.19602v6}{[source]}.
\bibitem{DalCengio2025} S. Dal Cengio, P. E. Harunari, V. Lecomte, and M. Polettini. Mutual Multilinearity of Nonequilibrium Network Currents. \emph{SciPost Physics} \textbf{19}, 111 (2025); arXiv:2502.04298v2 (2026). \href{https://doi.org/10.21468/SciPostPhys.19.4.111}{[source]}.
\bibitem{Meer2022} J. van der Meer, B. Ertel, and U. Seifert. Thermodynamic Inference in Partially Accessible Markov Networks: A Unifying Perspective from Transition-Based Waiting Time Distributions. \emph{Physical Review X} \textbf{12}, 031025 (2022). \href{https://doi.org/10.1103/PhysRevX.12.031025}{[source]}.
\bibitem{Maier2025} A. M. Maier, U. Seifert, and J. van der Meer. From observed transitions to hidden paths in Markov networks. \emph{Physical Review Research} \textbf{7}, 033067 (2025). \href{https://doi.org/10.1103/p4k1-1dvb}{[source]}.
\bibitem{Gu2026} J. Gu. Excursion-Resolved Thermodynamic Inference without Observing Reverse Transitions. arXiv:2609.39205v2 (2026). \href{https://arxiv.org/abs/2609.39205v2}{[source]}.
\bibitem{Polettini2017} M. Polettini and M. Esposito. Effective Thermodynamics for a Marginal Observer. \emph{Physical Review Letters} \textbf{119}, 240601 (2017). \href{https://doi.org/10.1103/PhysRevLett.119.240601}{[source]}.
\bibitem{Aravind2026} A. Aravind, A. Chatterjee, S. Ghosh, R. Gurjar, R. Raj, and C. Saha. Learning Read-Once Determinants and the Principal Minor Assignment Problem. arXiv:2603.04255v1 (2026). \href{https://arxiv.org/abs/2603.04255v1}{[source]}.
\bibitem{Chatterjee2024} A. Chatterjee, S. Ghosh, R. Gurjar, and R. Raj. Characterizing and Testing Principal Minor Equivalence of Matrices. arXiv:2410.01961v1 (2024). \href{https://arxiv.org/abs/2410.01961v1}{[source]}.
\bibitem{BenvenutiFarina2004} L. Benvenuti and L. Farina. A Tutorial on the Positive Realization Problem. \emph{IEEE Transactions on Automatic Control} \textbf{49}, 651--664 (2004). \href{https://doi.org/10.1109/TAC.2004.826715}{[source]}.
\bibitem{SugiyamaSato2022} T. Sugiyama and K. Sato. Kron Reduction and Effective Resistance of Directed Graphs. arXiv:2202.12560v2 (2022). \href{https://arxiv.org/abs/2202.12560v2}{[source]}.
\bibitem{MacKayRobinson2018} R. S. MacKay and J. D. Robinson. Aggregation of Markov flows I: theory. \emph{Philosophical Transactions of the Royal Society A} \textbf{376}, 20170232 (2018). \href{https://doi.org/10.1098/rsta.2017.0232}{[source]}.
\bibitem{Poinas2026} A. Poinas. On determinantal point processes with nonsymmetric kernels. \emph{Electronic Journal of Probability} \textbf{31}, paper 94, 1--32 (2026); arXiv:2406.03360v4 (version consulted). \href{https://doi.org/10.1214/26-EJP1550}{[source]}.
\bibitem{Brunel2018} V.-E. Brunel. Learning Signed Determinantal Point Processes through the Principal Minor Assignment Problem. \emph{Advances in Neural Information Processing Systems} \textbf{31} (2018); arXiv:1811.00465. \href{https://papers.nips.cc/paper_files/paper/2018/hash/e1228be46de6a0234ac22ded31417bc7-Abstract.html}{[source]}.
\bibitem{BaoLiangFPT2026} R. Bao and S. Liang. Exact First-Passage Time Response Theory from Steady-State Response. arXiv:2608.11202v1 (2026). \href{https://arxiv.org/abs/2608.11202v1}{[source]}.
\bibitem{Lean4} L. de Moura and S. Ullrich. The Lean 4 Theorem Prover and Programming Language. \emph{Automated Deduction---CADE 28}, 625--635 (2021). \href{https://doi.org/10.1007/978-3-030-79876-5_37}{[source]}.
\bibitem{Mathlib} The mathlib Community. The Lean Mathematical Library. \emph{Certified Programs and Proofs}, 367--381 (2020). \href{https://doi.org/10.1145/3372885.3373824}{[source]}.
\end{thebibliography}
\end{document}